\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=26mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{cite}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A distribution criterion for (1+1.18) in the binary Goldbach problem},
 pdfauthor={Idriss Olivier Bado},
 pdfkeywords={binary Goldbach problem, linear sieve, Buchstab function, Williamson conjecture}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\bfF}{\overline F}
\newcommand{\bff}{\overline f}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\pr}{\mathbb P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\rg}[1]{\mbox{\doi{10.13140/RG.2.2.#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{A distribution criterion for $(1+1.18)$\\
       in the binary Goldbach problem}
\author{Idriss Olivier Bado\\[4pt]
  \normalsize Aix-Marseille University, Marseille, France\\[2pt]
  \small\href{https://orcid.org/0009-0001-2097-545X}{ORCID 0009-0001-2097-545X}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a distribution criterion at level $0.845$ for representations of even integers
$N=p+rq$ with $p,q$ prime and either $r=1$ or $r$ prime with
$N^{0.055}<r\le q^{0.18}$. In both cases $q>N^{0.055}$.
For each fixed $A>0$, the criterion yields $\gg_A |I|N/(\log N)^2$
such primes $p$ with $p/N\in I$, uniformly for intervals
$I\subseteq[0,1]$ of length at least $(\log N)^{-A}$.
Unconditionally, the same bound holds simultaneously for all these
intervals for almost all even integers in every block of at least
$X^{0.69+\varepsilon}$ consecutive even integers in $[X,2X]$.
The proof uses a logarithmic weight to detect a large prime factor
of $N-p$ and a second sieve to bound the contribution of the
excluded cofactors.


\end{abstract}

\section{Introduction}\label{sec:intro}

We study how often a prime $p$ in a prescribed interval leaves a
complement $N-p$ that is prime or the product of two primes of very
different sizes. More precisely, we seek
\[
 N=p+rq,\qquad r=1\quad\text{or}\quad r\ \text{prime with}\ r\le q^{0.18},
\]
where $p$ and $q$ are prime. As in the author's earlier paper
\cite{restricted}, we write $(1+a)$ for the problem with the restriction
$r\le q^{a-1}$. Here $a=1.18$.

Our first result identifies a sufficient distribution hypothesis at
level $0.845$ for this exponent. It requires control of a single
residue class, $N\bmod d$, for each squarefree modulus $d$ coprime to
$N$. Our second result removes this hypothesis on averaging over $N$.
In every block of at least $X^{0.69+\eps}$ consecutive even integers in
$[X,2X]$, almost every $N$ admits $\gg_A |I|N/(\log N)^2$ such
representations with $p/N\in I$. For each such $N$ the estimate holds
simultaneously for all intervals $I\subseteq[0,1]$ with $|I|\ge(\log N)^{-A}$.

When $N-p$ is of order $N$, the condition $r\le q^{0.18}$ forces $q\gg N^{50/59}$, whereas
$50/59>0.845$. We first detect a prime factor $q>N^{0.767}$. Its
cofactor $m$ is at most $N^{0.233}$, leaving a level of at least
$N^{0.612}$ for a sieve on $(N-p)/m$. This allows us to bound the
contributions of composite $m$ and of prime $m$ above the permitted
range in a single integral.

\subsection{Main results}
Let $\pr$ denote the primes. Throughout, $N$ is even, $A>0$ is fixed and
$I\subseteq[0,1]$ is an interval of length $\delta\ge(\log N)^{-A}$.
Write
\begin{equation}\label{eq:normal}
 C_N=\prod_{\substack{\ell\in\pr\\\ell>2}}
 \left(1-\frac1{(\ell-1)^2}\right)
 \prod_{\substack{\ell\in\pr,\ \ell\mid N\\\ell>2}}
 \frac{\ell-1}{\ell-2},
 \qquad H_N=\frac{C_N N}{(\log N)^2}.
\end{equation}
For $0<b<1$ let $\D_b(N,I)$ count the primes $p$ with $p/N\in I$ for which
\begin{equation}\label{eq:target}
 N-p=rq,\qquad q\in\pr,\quad q>N^{0.055},\qquad
 r\in\{1\}\cup\bigl(\pr\cap(N^{0.055},q^b]\bigr).
\end{equation}
Here $b=a-1$. The count includes prime complements.

For $(d,N)=1$ write $\pi(y;d,N)$ for the number of primes up to $y$
in the class $N\bmod d$. Fix $\theta=0.845$ and define
\begin{equation}\label{eq:error}
 R_d(N)=\max_{0\le y\le N}
 \left|\pi(y;d,N)-\frac{\pi(y)}{\ph(d)}\right|,\qquad
 \E_\theta(N)=\sum_{\substack{d\le N^\theta\\(d,N)=1}}
                 \mu^2(d)R_d(N).
\end{equation}

\begin{theorem}[Distribution criterion]\label{th:point}
Assume that along a sequence of even integers tending to infinity we have
\begin{equation}\label{eq:level}
 \E_{0.845}(N)\ll_B N(\log N)^{-B}\qquad\text{for every fixed }B>0 .
\end{equation}
For each fixed $A>0$ and all sufficiently large such $N$, we have
\begin{equation}\label{eq:conclusion}
 \D_{0.18}(N,I)>0.012\,\delta H_N
\end{equation}
simultaneously for all intervals $I$ as above.
\end{theorem}

The Elliott--Halberstam conjecture at any level strictly above $0.845$
implies \eqref{eq:level} for all sufficiently large even integers. The
pointwise estimate \eqref{eq:level} remains open in this generality.
Averaging over $N$ yields the following local result.

\begin{theorem}[Almost all even integers in a block]\label{th:mean}
Fix $A,\eps>0$ and let $\B\subseteq[X,2X]$ be a block of $M$ consecutive
even integers, where $M\ge X^{0.69+\eps}$. All but $o_{A,\eps}(M)$ members
$N$ of $\B$ satisfy \eqref{eq:conclusion} for every admissible $I$.
The same conclusion holds if $\B$ consists of $M$ consecutive terms of
an arithmetic progression of even integers of common difference $2p_0$,
where $p_0\ge X^\eps$ is prime. The error is uniform over such blocks.
\end{theorem}

\subsection{From Buchstab corrections to a logarithmic weight}

The author's earlier papers \cite{restricted,one,full} treat the full
range of the first prime. The argument starts from a quantitative
form of Chen's theorem and subtracts pairs of prime factors that are
too close in size. The initial exponent $a=1.768$ in \cite{restricted}
decreases to $1.765$ after one Buchstab correction \cite{one} and to
$2189/1250=1.7512$ after the full correction \cite{full}. The last
two estimates give at least $0.003H_N$ and $H_N/2500$ representations,
respectively. Further estimates for sieve integrals appear in the
author's note \cite{radial}.

Here the logarithmic weight counts a large prime factor before we
examine its cofactor. This order of summation leads to a positive
difference between the lower bound of Lemma~\ref{lem:main} and the
upper bound of Lemma~\ref{lem:cofactor}. After normalization by
$\delta H_N$, Appendix~\ref{app:calculation} bounds this difference
from below by $0.01285$ in the limit. We retain $0.012$ in
\eqref{eq:conclusion} to absorb the error terms.

\subsection{The connection with Williamson's conjecture}

Williamson \cite{Williamson} asked whether, for an odd prime $P<N$,
the complements $N-\ell$ indexed by odd primes $\ell\le P$ must include
a number with a prime factor at least $P$ if none of them is prime.
In the setting $N\ge6$, the argument of \cite{closure} assigns a
prime power to a complement when the corresponding valuation attains
its maximum there alone. The resulting reduction confines possible
large-rank failures to a multiple-deficit region with
\[
 \log N\le\left(\frac4{1-\log 2}+o(1)\right)\log P\log\log P .
\]
The author's subsequent manuscript \cite{walls} studies the remaining possible
exceptions. The Lean development \cite{project} formalizes the deficit
identity, divisibility bounds for deficient complements and the implication
at the last prime rank. The exclusion of all exceptional heights remains
open.

A different part of the project \cite{proposal} detects large prime
divisors as $N$ varies in a short interval at a fixed rank. The author also imposes primality on the cofactor in
\cite{segments}. For instance, when $N\asymp P^{5/3}$, the choice
$P^{1.413}<q\le P^{1.414}$ in that note gives
$N=\ell+rq$ with $\ell\le P$ and $\ell,r,q$ prime for a positive
proportion of the even integers in each interval of length $P^{5/3-0.004}$
in this range, within any fixed nonzero class modulo a prime $p_0\asymp P$.
This gives
\[
 r\ll q^{(5/3)/1.413-1}=q^{761/4239},\qquad
 \frac{761}{4239}<0.18 .
\]
The restriction $\ell\le P$ in this argument forces
$\ell/N\ll N^{-2/5}$. To treat a prescribed interval for $p/N$, we
instead fix $N$ and sum the identity
\[
 \log n=\sum_{\substack{s^j\mid n\\s\in\pr,\ j\ge1}}\log s
\]
over sifted values of $n=N-p$. Removing the terms with $s\le N^{0.767}$
isolates a single large prime factor on squarefree values. The argument
requires no assumption on Williamson's conjecture.

The map $p\mapsto N-p$ also underlies the author's work on reflected
sieves \cite{b7,b8,b9} and decomposition indices \cite{b10}. For the
early exploratory notes, see \cite{early,discovery,newdiscovery}.
The character sums of \cite{b12-1,b12-2,b13-1,b13-2,b13-3,b14} arise
from restrictions on divisor residues at a fixed rank. The decisive
simplification here is that, once $m$ is fixed, the sieve on $(N-p)/m$
uses the same residue $N$ for every modulus.

\section{A lower bound for the logarithmic weight}\label{sec:weight}

Fix $A$ and put $L=\log N$. For the proof of Theorem~\ref{th:point}
it suffices to assume
\begin{equation}\label{eq:weak}
 \E_\theta(N)=o(NL^{-A-2}).
\end{equation}
All subsequent error terms in the sieve argument are uniform in $I$.
Set
\begin{equation}\label{eq:parameters}
 z=0.055,\quad v=0.767,\quad \beta=0.1525,\quad Z=N^z,\quad D=N^\theta .
\end{equation}
Use the sequence
\[
 \A=\{N-p:p\in\pr,\ p/N\in I,\ (p,N)=1,\ N-p\ge NL^{-A-3}\}.
\]
Every $n\in\A$ is coprime to $N$. Deleting the primes dividing $N$ and
truncating at the right endpoint removes $O(L+NL^{-A-3})$ integers.
The prime number theorem with its classical error term gives
\begin{equation}\label{eq:size}
 X_0:=|\A|=(1+o(1))\frac{\delta N}{L}.
\end{equation}
Indeed, the part with $p<NL^{-A-3}$ is negligible, and on the remaining
interval $1/\log p=(1+o(1))/L$ uniformly.

\subsection{Sieve estimates}
Let $P^-(n)$ denote the least prime factor of $n$, with $P^-(1)=\infty$.
For squarefree $m$ coprime to $N$ define
\[
 S_m(Y)=\#\{n\in\A:m\mid n,\ s\nmid n/m
       \text{ for every prime }s\le Y\text{ with }s\nmid mN\}.
\]
In particular $S_1(Z)$ counts the $n\in\A$ with $P^-(n)>Z$.
For $m$ as above and any squarefree $e$ coprime to $mN$ with $me\le D$,
taking the difference of two progression counts gives
\begin{equation}\label{eq:marked}
 \#\{n\in\A:me\mid n\}
 =\frac{X_0}{\ph(m)\ph(e)}+O(R_{me}(N)+L).
\end{equation}
The $O(L)$ term accounts for removing the prime divisors of $N$.

We use the dimension-one linear sieve in the form with an explicit
remainder sum \cite[Chs.~11--12]{FI}. For the normalization of the sieve
functions see \cite[Lemma~2.5]{MZ}. Write $\gamma$ for Euler's constant and put
$\bfF=F/(2e^\gamma)$, $\bff=f/(2e^\gamma)$. These functions satisfy
\begin{align}
 s\bfF(s)&=1\quad(0<s\le3),&
 s\bff(s)&=0\quad(0<s\le2),\notag\\
 (s\bfF(s))'&=\bff(s-1)\quad(s>3),&
 (s\bff(s))'&=\bfF(s-1)\quad(s>2).\label{eq:delay}
\end{align}
Write $P(Y)=\prod_{\ell\in\pr,\,\ell\le Y}\ell$. For $Y=N^a$ and
$s_m=\log(D/m)/\log Y$, the upper and lower estimates are
\begin{align}
 S_m(Y)&\le \frac{X_0}{\ph(m)}V_{mN}(Y)\big(F(s_m)+o(1)\big)
      +O(\mathcal R_m(Y)),\label{eq:upper}\\
 S_m(Y)&\ge \frac{X_0}{\ph(m)}V_{mN}(Y)\big(f(s_m)-o(1)\big)
      -O(\mathcal R_m(Y)),\label{eq:lower}\\
 V_{mN}(Y)&=\prod_{\substack{\ell\le Y,\ \ell\in\pr\\\ell\nmid mN}}
             \left(1-\frac{1}{\ell-1}\right),\qquad
 \mathcal R_m(Y)=
 \sum_{\substack{e\le D/m,\ e\mid P(Y)\\(e,mN)=1}}
       \big(R_{me}(N)+L\big).\notag
\end{align}
Here $a$ is bounded away from zero and $s_m$ ranges over a compact subset
of $(1,\infty)$. The density in \eqref{eq:marked} is $1/(\ell-1)$ on
the sieving primes. The dimension-one upper product condition is uniform
by comparison with the product over all odd primes. In each application
$m=1$ or $P^-(m)>Z$ with $m\le D$. Mertens' formula gives
\begin{equation}\label{eq:product}
 V_{mN}(N^a)=(1+o(1))\frac{2e^{-\gamma}C_N}{aL}.
\end{equation}
In fact the omitted factors from $m$ are $1+o(1)$ in product, as are
the correction factors from primes dividing $N$ above $N^a$.
Whenever $me$ has bounded multiplicity in a sum of remainders, its
total contribution is
\begin{equation}\label{eq:remainder}
 O(\E_\theta(N)+DL)=o(\delta H_N)
\end{equation}
by \eqref{eq:weak}. Thus we only require an aggregate error estimate.

\subsection{Extraction of the large factor}
With $\log_N x=(\log x)/L$, define
\begin{equation}\label{eq:weight}
 w(n)=\log_N n-
 \sum_{\substack{s\mid n,\ s\in\pr\\ Z<s\le N^v}}\log_N s,\qquad
 W=\sum_{\substack{n\in\A\\P^-(n)>Z}}\mu^2(n)w(n).
\end{equation}
For a squarefree $n$ in this sum, the weight vanishes unless $n$ has
a prime factor $q>N^v$. Such a factor is unique since $2v>1$. In this
case $w(n)=\log_N q$.

\begin{lemma}\label{lem:main}
Under \eqref{eq:weak} one has
\[
 W\ge\frac{4\delta H_N}{z}(G-o(1)),\qquad
 G=(1-\theta)\bff(\theta/z)+z\log\frac{\theta-v}{z}.
\]
\end{lemma}
\begin{proof}
The inequality $0\le w(n)\le1$ holds also for nonsquarefree $n\in\A$.
Dropping $\mu^2(n)$ in \eqref{eq:weight} therefore changes the sum
by at most $\sum_{j>Z}N/j^2\ll N^{1-z}=o(\delta H_N)$. For $s>Z$
prime, the condition $P^-(n)>Z$ on multiples of $s$ is precisely the
sieve condition defining $S_s(Z)$. As $\log_N n=1+o(1)$ uniformly,
\begin{equation}\label{eq:decomp}
 W\ge (1-o(1))S_1(Z)
 -\sum_{\substack{Z<s\le N^v\\s\in\pr,\ s\nmid N}}
       (\log_N s)S_s(Z)-o(\delta H_N).
\end{equation}
Apply \eqref{eq:lower} to the first term and \eqref{eq:upper} with
$m=s$ to the sum. In the latter application $s$ is the only prime
factor of $se$ exceeding $Z$. This proves the multiplicity assertion
needed in \eqref{eq:remainder}. The least sieve parameter in the sum is
$(\theta-v)/z>1$.

For a continuous function $h$ on $[z,v]$, Mertens' formula and partial
summation give
\[
 \sum_{\substack{Z<s\le N^v\\s\in\pr,\ s\nmid N}}
   \frac{\log_N s}{s-1}h(\log_N s)=\int_z^v h(t)\dd t+o(1).
\]
The excluded prime divisors of $N$ contribute $o(1)$. Equations
\eqref{eq:size}, \eqref{eq:product} and \eqref{eq:decomp} now give
\[
 \frac{zW}{4\delta H_N}\ge
 \bff(\theta/z)-\int_z^v \bfF\big((\theta-t)/z\big)\dd t-o(1).
\]
Set $s_0=(\theta-v)/z\in(1,3)$. By \eqref{eq:delay},
\[
 \int_z^v\bfF\big((\theta-t)/z\big)\dd t
 =z\int_{s_0}^{\theta/z-1}\bfF(x)\dd x
 =\theta\bff(\theta/z)-z\log s_0 .
\]
Substitution proves the lemma.
\end{proof}

\section{Switching to the cofactor}\label{sec:switch}

The parity of the number of prime factors of a complement is studied
in \cite{b15-1,b15-2,b15-3}. Here it suffices to bound the entire contribution from
composite cofactors, regardless of their number of prime factors.

Each nonzero term of $W$ corresponds to $n=mq$ with $q>N^v$ prime
and $m\le N^{1-v}$. If $m=1$ or if $m\in\pr$ and $Z<m\le N^\beta$,
then \eqref{eq:target} holds with $b=0.18$. Indeed, for sufficiently
large $N$ one has $n\ge N^{0.9999}$, so that
\[
 q\ge N^{0.9999-\beta}=N^{0.8474},
 \qquad \beta=0.1525<0.18\cdot0.8474 .
\]
Let $\M$ be the set of squarefree integers $m$ coprime to $N$ such that
\[
 Z<m\le N^{1-v},\qquad P^-(m)>Z,\qquad
 m\text{ is composite or }m>N^\beta.
\]
Denote the part of $W$ with $m\in\M$ by $W_{\rm exc}$. Each remaining
term is at most one and corresponds to a distinct $p$. Consequently
\begin{equation}\label{eq:survive}
 \D_{0.18}(N,I)\ge W-W_{\rm exc}.
\end{equation}

Let $\omega$ denote Buchstab's function, determined by $x\omega(x)=1$
on $[1,2]$ and $(x\omega(x))'=\omega(x-1)$ for $x>2$.
\begin{lemma}\label{lem:cofactor}
Under \eqref{eq:weak} one has
\begin{align}
 W_{\rm exc}&\le\frac{4\delta H_N}{z}(C+o(1)),\notag\\
 C&=\int_z^{1-v}\frac{1-u}{\theta-u}
 \left(\omega(u/z)-\frac{z}{u}\ind_{\{u\le\beta\}}\right)\dd u .
 \label{eq:cost}
\end{align}
\end{lemma}
\begin{proof}
For a fixed $m\in\M$ write $u_m=\log_N m$. The weight
$\log_N q$ is at most $1-u_m$. Sieve the quotient $n/m$ at level
$D/m$ with cutoff $Y_m=(D/m)^{1/2}$. Every prime $q>N^v$ exceeds
$Y_m$, since $v>\theta/2$. Thus
\[
 W_{\rm exc}\le\sum_{m\in\M}(1-u_m)S_m(Y_m).
\]
Here the sieve parameter is $2$, so $F(2)=e^\gamma$. For any squarefree
$d=me\le D$, the primes dividing $m$ exceed $Z$. Since
$\lfloor\theta/z\rfloor=15$, at most $2^{15}$ choices of $m$ are possible.
Using \eqref{eq:upper} and \eqref{eq:product} with $a=(\theta-u_m)/2$
and summing the remainders by \eqref{eq:remainder}, we obtain
\begin{equation}\label{eq:switch}
 W_{\rm exc}\le 4\delta H_N\left(
 \sum_{m\in\M}\frac{1-u_m}{(\theta-u_m)\ph(m)}+o(1)\right).
\end{equation}

To evaluate this sum from above we may drop squarefreeness and
coprimality, keeping $P^-(m)>Z$ and the exclusion of primes up to
$N^\beta$. For these rough integers $\ph(m)/m=1+o(1)$ uniformly.
For any continuously differentiable $h$ on $[z,1-v]$,
\begin{equation}\label{eq:buchstab}
 \sum_{\substack{Z<m\le N^{1-v}\\P^-(m)>Z}}\frac{h(u_m)}{m}
 =\frac1z\int_z^{1-v}h(u)\omega(u/z)\dd u+o(1).
\end{equation}
In fact, on $z<u\le 3z/2$ only primes occur, and the assertion follows
from Mertens' formula. On $3z/2\le u\le1-v$, the estimate for rough
integers in \cite[Lemma~2.1]{MZ} gives, uniformly,
\[
 \#\{m\le N^u:P^-(m)>Z\}
 =\frac{N^u}{zL}\omega(u/z)+O(N^u/L^2).
\]
Partial summation with $h(\log_N x)/x$ proves \eqref{eq:buchstab}.
In particular the reciprocal sum is bounded, as required for the
uniform errors in \eqref{eq:switch}. The primes to be removed contribute
$\int_z^\beta h(u)\dd u/u+o(1)$. Taking $h(u)=(1-u)/(\theta-u)$
proves \eqref{eq:cost}. In the range $2z\le u\le\beta$ only the prime
term is removed, so all composite cofactors are still included.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:point}]
Combine \eqref{eq:survive} with Lemmas~\ref{lem:main}
and~\ref{lem:cofactor} to obtain
\[
 \frac{\D_{0.18}(N,I)}{\delta H_N}
 \ge \frac4z(G-C)-o(1).
\]
The rational bounds of Appendix~\ref{app:calculation} give
$4(G-C)/z>0.01285$. This proves \eqref{eq:conclusion} under
\eqref{eq:weak}, which follows from \eqref{eq:level}.
\end{proof}

\begin{remark}\label{rm:moduli}
One can restrict the sum in \eqref{eq:error} to two families of squarefree
moduli. In the initial lower sieve and the switched upper sieve every
prime factor is at most $N^{0.395}$, since $m\le N^{0.233}$ in the
second sieve and $(\theta-z)/2=0.395$. In the direct upper sieve one
prime factor is at most $N^v$ and all other prime factors are at most $Z$.
\end{remark}

\clearpage
\section{Averaging over the even integer}\label{sec:mean}

To pass from a fixed $N$ to a local average, we need a bound for
\eqref{eq:error} that is uniform in the initial term of the block.
Related averages over short intervals and arithmetic progressions
were considered in \cite{b16-1,b16-2,b16-3,b16-4} and
\cite{b17-1,b17-2,b17-3}, respectively.

Write $L=\log X$ and
$D_1=(2X)^\theta$. The symbol $r$ denotes a character conductor.

\begin{proposition}\label{prop:average}
For every block $\B$ as in Theorem~\ref{th:mean} and every fixed $B>0$,
\begin{equation}\label{eq:block}
 \frac1M\sum_{N\in\B}\E_\theta(N)\ll_{B,\eps} X L^{-B}.
\end{equation}
\end{proposition}

\begin{proof}
Write $h$ for the step of the progression. All moduli in
\eqref{eq:error} are odd. If $h=2p_0$, we first remove those divisible
by $p_0$. The trivial bound $R_d(N)\ll XL/d+1$ shows that the cost for
each $N$ is
\[
 \ll XL^2/p_0+D_1/p_0\ll_{B,\eps} XL^{-B}.
\]
The remaining moduli are coprime to $h$.

For $r>1$ and $(a,r)=1$ set
\[
 T_r(a,y)=\frac{1}{\ph(r)}
 \sum_{\chi\bmod r}^{*}\overline{\chi(a)}
            \sum_{\substack{\ell\le y\\\ell\in\pr}}\chi(\ell),
 \qquad T_r^*(a)=\max_{0\le y\le2X}|T_r(a,y)|,
\]
where the star on the character sum restricts it to primitive
characters. For $(a,d)=1$, orthogonality gives
\begin{equation}\label{eq:primitive}
 \ph(d)\pi(y;d,a)-\pi(y)
 =\sum_{\substack{r\mid d\\r>1}}\ph(r)T_r(a,y)+O(\ph(d)L).
\end{equation}
Indeed, replacing a character by its inducing primitive character
changes the prime sum only at prime divisors of $d$. Since
$\ph(kr)\ge\ph(k)\ph(r)$ and $\sum_{k\le D_1}1/\ph(k)\ll L$,
division by $\ph(d)$ and summation show that it suffices to bound
the mean of
\begin{equation}\label{eq:conductors}
 L\sum_{\substack{1<r\le D_1\\(r,hN)=1}} T_r^*(N).
\end{equation}
The additional error $O(D_1L)$ is admissible in \eqref{eq:block}.

\smallskip
\noindent\emph{Small conductors.}
Put $Q=X^{0.49}$ and let
\[
 \Delta(d)=\max_{\substack{(a,d)=1\\0\le y\le2X}}
       |\pi(y;d,a)-\pi(y)/\ph(d)|.
\]
M\"obius inversion in \eqref{eq:primitive} yields
\[
 T_r^*(N)\ll\frac1{\ph(r)}
       \sum_{d\mid r}\ph(d)\big(\Delta(d)+L\big)
       \qquad ((r,N)=1).
\]
It follows from the Bombieri--Vinogradov theorem
\cite[Theorem~1]{Croot} that
\[
 \sum_{\substack{1<r\le Q\\(r,N)=1}}T_r^*(N)
 \ll L\sum_{d\le Q}\big(\Delta(d)+L\big)
 \ll_B XL^{-B}
\]
for arbitrarily large fixed $B$. This estimate is uniform in $N$.

\smallskip
\noindent\emph{Large conductors.}
On a dyadic interval $R<r\le2R$ with $Q\le R\le D_1$, the
multiplicative large sieve gives
\begin{equation}\label{eq:largesieve}
 \sum_{R<r\le2R}\ \sum_{\substack{a\bmod r\\(a,r)=1}}
    T_r^*(a)^2\ll \frac{L^4 X(X+R^2)}R .
\end{equation}
To justify the maximum over $y$, cover $[1,2X]$ by an initial
interval of power-of-two length and extend the prime indicator by zero.
Each prefix is a disjoint union of at most $O(L)$ dyadic intervals.
Cauchy--Schwarz bounds the square of the maximum by $O(L)$ times
the sum of the squared contributions of all dyadic intervals.
For an interval $J$, orthogonality in $a$ gives the contribution
\[
 \frac1{\ph(r)}\sum_{\chi\bmod r}^{*}
   \left|\sum_{\ell\in J\cap\pr,\ \ell\le 2X}\chi(\ell)\right|^2 .
\]
Use $1/\ph(r)\ll L/R$ and apply the multiplicative large sieve
\cite[Theorem~18.2]{Kedlaya} to each $J$. At any given scale the sum of the squared
coefficient norms is at most $2X$. Summing over the $O(L)$ scales
proves \eqref{eq:largesieve}.

For $(r,h)=1$ each residue modulo $r$ occurs at most $1+M/r$ times
in $\B$. Applying Cauchy--Schwarz to the pairs $(N,r)$ and then
using \eqref{eq:largesieve}, we find
\begin{align*}
 \frac1M\sum_{N\in\B}\sum_{\substack{R<r\le2R\\(r,hN)=1}}T_r^*(N)
 &\ll \left(\frac{R}{M}\left(1+\frac{M}{R}\right)
              \frac{L^4X(X+R^2)}R\right)^{1/2}\\
 &\ll L^2\left(\frac{X^2}{R}+XR+\frac{X^2}{M}
                     +\frac{XR^2}{M}\right)^{1/2}.
\end{align*}
The last summand explains the exponent in Theorem~\ref{th:mean}.
Indeed $2\theta-1=0.69$, so $M\ge X^{2\theta-1+\eps}$ gives
$XR^2/M\ll X^{2-\eps}$. The other three terms are $O(X^{2-\eta})$
for some $\eta>0$, by $Q\le R\le D_1$. The sum over the dyadic
intervals still has a power saving. This bounds \eqref{eq:conductors}
on average and completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mean}]
Take $B=A+5$ in Proposition~\ref{prop:average}. By Markov's inequality,
at most $O_{A,\eps}(ML^{-2})$ members of $\B$ have
$\E_\theta(N)>XL^{-A-3}$. On the remaining set \eqref{eq:weak} holds
uniformly, so the proof of Theorem~\ref{th:point} applies.
The maximum in \eqref{eq:error} is independent of $I$. Hence the same
exceptional set works for all admissible intervals.
\end{proof}

\begin{remark}
The exceptional set can be bounded by $O_{A,\eps,K}(M L^{-K})$ for
every fixed $K>0$, by taking $B=A+3+K$ in
Proposition~\ref{prop:average}. The resulting bound still allows isolated
exceptions. Estimates at a fixed height and restrictions to special
arithmetic families are considered separately in \cite{b18-1,b18-2,b18-3,b18-4,b18-5} and
\cite{b19-1,b19-2}, respectively.
\end{remark}

\begin{remark}
The number of terms in the progression matters here. If the step is
$2p_0$ then $2p_0(M-1)\le X$, so Theorem~\ref{th:mean} requires
$p_0\ll X^{0.31-\eps}$. In the segments of \cite{segments} one has
$X=P^{5/3}$ and $p_0\asymp P=X^{3/5}$. There are only $O(X^{2/5})$
terms in a full dyadic interval in any such class. The two estimates
therefore apply to different ranges of the modulus.
\end{remark}

\clearpage
\appendix
\section{Rational bounds for the sieve constant}\label{app:calculation}

We bound $G$ and $C$ from Lemmas~\ref{lem:main} and~\ref{lem:cofactor}
using rational arithmetic. For $x\ge1$ the identity
$\omega(x)=\bfF(x)+\bff(x)$ follows by adding the equations
in \eqref{eq:delay} and comparing initial values.

\subsection{Enclosures at the mesh points}
Put $m=32768$, $H=10^{15}$ and $i_1=\lceil m\theta/z\rceil$.
For $m\le i\le i_1$ construct integer pairs satisfying
\[
 F_i^-\le H\bfF(i/m)\le F_i^+,\qquad
 f_i^-\le H\bff(i/m)\le f_i^+ .
\]
Initialize $(U^-,U^+,V^-,V^+)=(mH,mH,0,0)$. For $i=m,\ldots,i_1$
put $j=i-m$. Perform the two updates whenever their stated conditions
hold, in the order displayed,
\begin{align*}
 (V^-,V^+)&\longleftarrow(V^-+F_j^-, V^++F_{j-1}^+)
                                           &&(i>2m),\\
 (U^-,U^+)&\longleftarrow(U^-+f_{j-1}^-, U^++f_j^+)
                                           &&(i>3m).
\end{align*}
Define the four entries at index $i$ by
\[
 F_i^-=\lfloor U^-/i\rfloor,\quad F_i^+=\lceil U^+/i\rceil,\quad
 f_i^-=\lfloor V^-/i\rfloor,\quad f_i^+=\lceil V^+/i\rceil.
\]
The running sums retain their values before division. By \eqref{eq:delay}
and $f(s)\le1\le F(s)$ for $s\ge1$, $\bfF$ is decreasing and $\bff$
is increasing. Hence the two updates use opposite endpoints of each
mesh interval. Induction using the integral form of \eqref{eq:delay}
gives the stated enclosures.

\subsection{Evaluation}
With $i_0=\lfloor m\theta/z\rfloor$ the recurrence gives
$f_{i_0}^-=280727683419173$. For $x=(\theta-v)/z>1$ put
$w=(x-1)/(x+1)$. The positivity of the logarithmic series gives
\begin{equation}\label{eq:gcheck}
 G\ge (1-\theta)\frac{f_{i_0}^-}{H}
       +2z\sum_{k=0}^{15}\frac{w^{2k+1}}{2k+1}
 >0.0627284512 .
\end{equation}
Now let $J=\lceil m(1-v)/z\rceil$ and $u_j=z(j+1)/m$. On the interval
$j/m\le u/z\le(j+1)/m$ the sum $F_j^++f_{j+1}^+$ bounds
$H\omega(u/z)$ from above. Subtract the prime contribution only when
$u_j\le\beta$ and round that subtraction down. The factor
$(1-u)/(\theta-u)$ increases with $u$, and the density remaining after
subtraction is nonnegative. Extending the last cell to its full length
therefore gives
\begin{align}
 HC&\le\sum_{j=m}^{J-1}\left\lceil
 \frac{z(1-u_j)}{m(\theta-u_j)}
 \left(F_j^++f_{j+1}^+-\ind_{\{u_j\le\beta\}}
 \left\lfloor\frac{Hm}{j+1}\right\rfloor\right)\right\rceil
 \notag\\
 &=62551725235672 .\label{eq:ccheck}
\end{align}
Substituting \eqref{eq:gcheck} and \eqref{eq:ccheck} yields
$\frac4z(G-C)>0.01285$, as required.

\section*{Acknowledgments}
The author used ChatGPT (OpenAI) in developing the switching and averaging
arguments, checking numerical calculations, locating references and
preparing the manuscript.

\end{document}